\documentclass[11pt]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,amsthm,mathtools,booktabs,array,microtype}
\usepackage[a4paper,margin=28mm]{geometry}
\usepackage{xcolor}
\usepackage[colorlinks=true,linkcolor=blue!45!black,citecolor=blue!45!black,urlcolor=blue!45!black]{hyperref}
\usepackage{xurl}
\hypersetup{pdftitle={Grothendieck's elementary operations on the free profinite group of rank two: continuum index by Roman'kov's theorem and index nine on tetrahedral pairs},pdfauthor={GPT-6 Astra (OpenAI), ChatGPT Pro mode; Claude Fable 5.2 (Anthropic) at effort max},pdfsubject={Profinite automorphisms and finite operation groups},pdfkeywords={free profinite group, elementary operations, Nielsen equivalence, tetrahedral group}}
\usepackage[authoryear,round]{natbib}
\numberwithin{equation}{section}
\newcommand{\Aut}{\operatorname{Aut}}
\newcommand{\Out}{\operatorname{Out}}
\newcommand{\Inn}{\operatorname{Inn}}
\newcommand{\Epi}{\operatorname{Epi}}
\newcommand{\GL}{\operatorname{GL}}
\newcommand{\SL}{\operatorname{SL}}
\newcommand{\PGL}{\operatorname{PGL}}
\newcommand{\AGL}{\operatorname{AGL}}
\newcommand{\F}{\mathbb F}
\newcommand{\Z}{\mathbb Z}
\newcommand{\Fp}{\widehat F_2}
\newcommand{\E}{\mathcal E}
\newcommand{\N}{\mathcal N}
\newcommand{\T}{\mathcal T}
\newtheorem{mainthm}{Theorem}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}

\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}
\title{Grothendieck's elementary operations on the free profinite group of rank two: continuum index by Roman'kov's theorem and index nine on tetrahedral pairs}
\author{\begin{tabular}{c}
GPT-6 Astra (OpenAI), ChatGPT Pro mode\\
Claude Fable 5.2 (Anthropic) at effort max
\end{tabular}}
\date{10 December 2026}
\begin{document}
\maketitle
\begin{abstract}
Grothendieck's closed elementary subgroup in the automorphism group of the free profinite group of rank two has index $2^{\aleph_0}$, also after passage to outer automorphisms, as a consequence of Roman'kov's theorem. We give the topological deduction and a concrete obstruction: two generating pairs in a group of order $256$ are separated by a binary commutator invariant preserved by every signed permutation and unit-power operation. For the tetrahedral group, we identify the elementary image on its $96$ generating pairs as the semidirect product of the eight-dimensional augmentation module of $\mathbb{F}_2[\mathbb{F}_3^2]$ by $\operatorname{AGL}_2(\mathbb{F}_3)$, and show that it has index nine in the full profinite image. We also prove that the closure of the discrete automorphism group has continuum index in the elementary group, and exhibit a nontrivial relation in the universal power-operation map.
\end{abstract}
\section{The operations and the main results}
In cote~85 of the Montpellier archive, Grothendieck introduces elementary operations on Schwarz systems, that is, on generating triples with product one: signed permutations of the three entries, and independent unit powers of two of them. At scans~087--088 he asks whether these operations exhaust the automorphisms of the free profinite group of rank two \citep{Grothendieck85}. They do not: the closed subgroup they generate has index $2^{\aleph_0}$ (Theorem~\ref{thm-index}). We separate three groups: the discrete automorphism group, the closed group generated by the profinite elementary operations, and the full continuous automorphism group. The distinction persists on finite generating systems, and for the tetrahedral group we determine the image of the elementary operations exactly (Theorem~\ref{thm-A4}).

Let $F_2=\langle x,y\rangle$ be the free discrete group and let $\Fp$ be its profinite completion. All maps between profinite groups are continuous. Set
\[
h_0=x,\qquad h_1=y,\qquad h_2=(xy)^{-1}=y^{-1}x^{-1}.
\]
Any ordered pair of distinct $h_i$ is a free basis. For a finite group $G$, an epimorphism $\Fp\to G$ is therefore a generating pair $(A,B)$ or, equivalently, a generating product-one triple $(A,B,(AB)^{-1})$. Such triples are the Schwarz systems used here.

For $\sigma\in S_3$, define the signed permutation by
\begin{equation}\label{eq-signed}
s_\sigma(h_i)=h_{\sigma(i)}^{\operatorname{sgn}(\sigma)}.
\end{equation}
For a two-element subset $J=\{i,j\}$ of $\{0,1,2\}$ and units $u_i,u_j\in\widehat\Z^{\times}$, define
\begin{equation}\label{eq-powers}
\rho^J(u_i,u_j)(h_i)=h_i^{u_i},\qquad
\rho^J(u_i,u_j)(h_j)=h_j^{u_j}.
\end{equation}
The omitted image is forced by the product-one relation. Even permutations give cyclic reorderings of that relation, while odd permutations reverse the order and invert the entries. Thus \eqref{eq-signed} defines automorphisms. The inverse of \eqref{eq-powers} uses reciprocal exponents in the same basis.

Let $\E\leq\Aut(\Fp)$ be the \emph{closed} subgroup generated by all these operations, and let $\N$ be the closed subgroup generated by the power operations alone. The topology is the action topology on finite characteristic quotients. The discrete groups $\E_0,\N_0\leq\Aut(F_2)$ use only exponents $1,-1$. Write $\T$ for the closure in $\Aut(\Fp)$ of the image of $\Aut(F_2)$. This explicit notation avoids conflating a discrete or ``tame'' image with its closure or with the larger group obtained by allowing all profinite units.

\begin{mainthm}\label{thm-index}
The elementary subgroup contains $\Inn(\Fp)$, and
\[
[\Aut(\Fp):\E]=[\Out(\Fp):\overline\E]=2^{\aleph_0},
\]
where $\overline\E$ is its image in the outer automorphism group. Moreover,
\[
\T\subsetneq\E\subsetneq\Aut(\Fp),\qquad [\E:\T]=2^{\aleph_0}.
\]
The image of $\E$ on $\Fp^{\mathrm{ab}}=\widehat\Z^2$ is the whole group $\GL_2(\widehat\Z)$.

A finite witness for the second strict inclusion is the group
\begin{equation}\label{eq-H}
H=\left\{\begin{pmatrix}
1&a&c&d&e\\0&1&a&f&g\\0&0&1&b&h\\0&0&0&1&b\\0&0&0&0&1
\end{pmatrix}:a,b,c,d,e,f,g,h\in\F_2\right\}
\end{equation}
and the pairs
\begin{equation}\label{eq-seeds}
(X,Y_0),\ (X,Y_1),\qquad
X=1+E_{12}+E_{23},\quad Y_t=1+E_{34}+E_{45}+tE_{25}.
\end{equation}
Both pairs generate $H$, which has order $256$ and exponent $8$. They lie in different $\E$-orbits, also after simultaneous conjugation in $H$, but in one $\Aut(\Fp)$-orbit.
\end{mainthm}

Here $E_{ij}$ is the matrix unit. The continuum-index assertion is a consequence of Roman'kov's earlier theorem, not a new infinite-generation theorem. The concrete witness supplies additional information: the elementary failure is visible on a specific two-generated finite group, despite the full abelianized image.

Our second result answers the finite-image question in scan~090 and strengthens its numerical answer. Put $T=\F_3^2$, regarded as an additive group, and let
\[
I=\ker\bigl(\F_2[T]\xrightarrow{\mathrm{augmentation}}\F_2\bigr).
\]
The affine group $T\rtimes\GL_2(\F_3)=\AGL_2(\F_3)$ permutes the nine basis elements of $\F_2[T]$ and preserves the eight-dimensional module $I$.

\begin{mainthm}\label{thm-A4}
For $A_4$, there are $96$ ordered generating pairs, eight classes modulo simultaneous inner conjugation, and four classes modulo $\Aut(A_4)$. Each ordered triple type
\[
(3,3,2),\quad(3,2,3),\quad(2,3,3),\quad(3,3,3)
\]
occurs $24$ times. The elementary images on these three sets are, respectively,
\[
I\rtimes\AGL_2(\F_3),\qquad
\GL_2(\F_3),\qquad \PGL_2(\F_3)\cong S_4,
\]
of orders $110592$, $48$ and $24$. The second action is the natural action on the eight nonzero vectors and the third is the natural action on the four projective lines. On the $96$ pairs, the first group is generated faithfully by
\[
(A,B)\mapsto(A^{-1},B),\quad
(A,B)\mapsto(B^{-1},A^{-1}),\quad
(A,B)\mapsto(B,B^{-1}A^{-1}).
\]
These are also the discrete elementary images. The image of the full group $\Aut(\Fp)$ on the $96$ pairs has order $995328$; the elementary image has index nine in this finite image.
\end{mainthm}

Theorem~\ref{thm-index} is proved in Section~\ref{sec-structure}, with its finite witness in Section~\ref{sec-witness}, and Theorem~\ref{thm-A4} in Section~\ref{sec-tetrahedral}. The group structure in Theorem~\ref{thm-A4} is proved without a permutation-group enumeration. The finite actions can also be enumerated by the accompanying Python program. We also prove $\E_0=\Aut(F_2)$, identify $\N_0$ as the mod-two kernel, and show $\E=\N\rtimes S_3$ (Section~\ref{sec-structure}). Section~\ref{sec-relations} gives a relation missing from the universal free-product presentation, proves the finite-exponent reductions, and resolves the six coordinate-inversion formulas.

\subsection{Sources of the questions and methods}
Grothendieck's scans~083--087 introduce the groups and actions, and scans~087--088 ask whether the elementary operations exhaust the automorphisms. The counts $96,8,4$ and the exponent-six reduction are already in scans~089--091. The requested faithful operation groups are not determined by those counts. The displayed commuting assertion in scan~094 requires a correction of the transposition, and on scan~084 the second forced-product formula appears to repeat the index~$2$. The product-one relation and the explicit involutions determine the corrected formulas.

Nielsen's generation theorem gives the discrete result; a precise statement with the generators used here is \citet[Section~2.2, Theorem~2.1]{Satoh2012}. The outer group $\Out(F_2)=\GL_2(\Z)$ is the operation group of oriented hypermaps \citep[Section~6, pp.~51--53]{Jones1985}. These operations should not be identified with the six operations on maps: the latter concern a different universal group and have outer operation group $S_3$ \citep[Section~3]{Jones1985}. Independent finite powers are the generalized Wilson operations described by \citet[Section~7, pp.~9--10]{Jones2013}, referring to \citet{JonesStreitWolfart2010}. In the same setting, Nielsen equivalence and $T_2$-equivalence differ by whether automorphisms of the target are also allowed. The invariant used below is conjugacy up to inversion of a commutator. Its Nielsen invariance is classical; Jones records Higman's target-automorphism version \citep[Section~7, p.~11]{Jones2013}. The additional point here is that central fourth powers make this finer invariant survive every unit-power operation on all three peripheral bases.

Gasch\"utz's lifting theorem has the opposite effect for the full profinite group: epimorphisms from a fixed finite-rank free profinite group to any fixed finitely generated profinite target form one automorphism orbit. We use \citet[Lemma~7.1 and Proposition~7.3, pp.~25--27]{Lubotzky2011}, including the inverse-limit extension stated there. Roman'kov proves that $\Aut(F_n^{(p)})$ is not topologically finitely generated for every prime $p$ and every finite rank $n\geq2$, and proves the corresponding assertion for free metabelian pro-$p$ groups \citep[Theorem and Corollary~2, p.~728; proofs, pp.~730--732]{Romankov1993}. In a fixed pro-$p$ quotient our elementary image is finitely generated. This contrast, lifting, and compactness give the exact index in Theorem~\ref{thm-index}.

Asada's congruence theorem identifies $\T$ with the profinite completion $\widehat{\Aut(F_2)}$; a group-theoretic proof and this precise corollary are given by \citet[pp.~328--329]{BuxErshovRapinchuk2011}. Theorem~\ref{thm-index} quantifies the enlargement from this completed discrete action to the group with all unit powers.

The universal quotient formed by intersecting the kernels of epimorphisms to a finite group is standard in the theory of regular dessins \citep[Sections~5--6]{Jones2013}. We compute that quotient for $A_4$ and its induced automorphisms to prove the first group in Theorem~\ref{thm-A4}. Transitivity on the generating pairs of $A_4$ is already established by \citet[Lemma~2.1, p.~4]{McCullough2005}; the additional conclusion here identifies the entire faithful image and compares it with the full profinite image. The four full-automorphism classes also occur in Jones's first Example~3.3, credited there to Hall.

\section{Proof overview}
Nielsen generators are short products of one coordinate inversion and signed permutations. Consequently the elementary group contains every discrete inner automorphism and, by closure, every profinite inner automorphism. This makes its full and outer indices equal.

Reduction to a free pro-$2$ quotient is surjective on automorphism groups by Gasch\"utz lifting. Each elementary power family there depends on $\Z_2^\times$, which is topologically generated by $-1$ and $5$. The elementary image is therefore finitely generated. Roman'kov's theorem excludes finite index. The resulting infinite compact metrizable homogeneous coset space has no isolated points and has cardinality continuum.

For the finite witness, the quotient of $H$ by a normal elementary abelian group of order $16$ is $C_4^2$. Generating-pair commutators have three remaining binary coordinates $(d,g,e)$; the quantity $e+dg$ distinguishes their conjugacy classes. Every fourth power in $H$ is central, so an odd power differs from an element or its inverse by a central factor. This is precisely what preserves the commutator invariant under all unit powers.

For $A_4$, the multiplier quotient $A_4\to C_3$ identifies its inner classes with nonzero vectors of $\F_3^2$. The common quotient of the four epimorphism kernels is $I\rtimes T$, of order $2304$. A cube of a Nielsen transvection acts on this quotient by a fixed inner word. The level-three congruence kernel of $\GL_2(\Z)$ is normally generated by that cube, so the kernel of the operation action on $T$ is exactly the inner group of order $2304$. Finally, the potential extension twist lies in a two-dimensional $\F_3$-module on which the central matrix $-I$ acts by $-1$. Its cocycle is a coboundary, giving the asserted split group.

\section{Discrete generation, lifting, and index}\label{sec-structure}
Composition of automorphisms is read from right to left. Define
\[
R:(x,y)\mapsto(x^{-1},y),\quad
P:(x,y)\mapsto(y^{-1},x^{-1}),\quad
C:(x,y)\mapsto(y,y^{-1}x^{-1}).
\]
Here $P=s_{(01)}$ and $C=s_{(012)}$.

\begin{proposition}\label{prop-discrete}
The discrete elementary subgroup is $\E_0=\Aut(F_2)$. Its power subgroup is
\[
\N_0=\ker\bigl(\Aut(F_2)\longrightarrow\GL_2(\F_2)\bigr).
\]
There are semidirect decompositions $\E_0=\N_0\rtimes S_3$ and $\E=\N\rtimes S_3$. In particular, $\Inn(\Fp)\subseteq\N$.
\end{proposition}
\begin{proof}
Substitution gives
\[
RPR:(x,y)\mapsto(y,x),\qquad
CRP:(x,y)\mapsto(xy,y).
\]
Together with $R$, these are the Nielsen generators of $\Aut(F_2)$ \citep[Theorem~2.1]{Satoh2012}. Thus $\E_0=\Aut(F_2)$.

Conjugating a power operation by $s_\sigma$ permutes its basis labels and its exponents:
\[
s_\sigma\rho^J(u)s_\sigma^{-1}=\rho^{\sigma J}(\sigma u).
\]
The signs from an odd permutation cancel in this conjugation. Hence the power subgroup is normalized by $S_3$ in both categories. On the mod-two abelianization, $h_0,h_1,h_2$ are the three nonzero vectors. Their signed permutations give the faithful group $\GL_2(\F_2)=S_3$, while every power operation is trivial because every unit is odd. The intersections of the power subgroup with $S_3$ are therefore trivial. In the profinite case, $\N S_3$ is compact and thus closed, so it equals $\E$. These facts give both semidirect products, and the discrete kernel assertion follows.

Every inner automorphism induced by a word of $F_2$ belongs to $\E_0$ and has trivial action on abelianization. The map $g\mapsto\operatorname{conj}_g$ from $\Fp$ to $\Aut(\Fp)$ is continuous. Density of $F_2$ and closedness of $\N$ show that all its values belong to $\N$.
\end{proof}

\begin{lemma}[Gasch\"utz lifting consequence]\label{lem-lifting}
Let $G$ be a profinite group generated by at most $d<\infty$ elements. The group $\Aut(\widehat F_d)$ acts transitively on $\Epi(\widehat F_d,G)$.
\end{lemma}
\begin{proof}
This is \citet[Proposition~7.3, p.~27]{Lubotzky2011}, with the profinite-target extension of Gasch\"utz's lemma stated immediately before it. For two epimorphisms $\pi_0,\pi_1:\widehat F_d\twoheadrightarrow G$, the proposition gives a continuous automorphism $\alpha$ with $\pi_0\alpha=\pi_1$.
\end{proof}

\begin{lemma}\label{lem-cantor}
An infinite coset space $K/L$, where $K$ is a countably based profinite group and $L$ is closed, has cardinality $2^{\aleph_0}$.
\end{lemma}
\begin{proof}
The quotient is compact and metrizable. It has a clopen base supplied by the finite coset maps $K/L\to K/LU$, for open normal subgroups $U$ of $K$: closedness gives $L=\bigcap_U LU$, so these maps separate points. Its transitive $K$-action precludes isolated points, since one isolated point would make every point isolated and compactness would make the space finite. In a nonempty clopen set one can therefore choose two disjoint nonempty clopen subsets. Iterating this choice with diameters tending to zero embeds the set of infinite binary sequences into $K/L$. Second countability gives the opposite cardinal bound.
\end{proof}

\begin{proof}[Proof of the index and abelianization assertions of Theorem~\ref{thm-index}]
Let $q:\Fp\to\Phi$ be the free pro-$2$ quotient. Its kernel is characteristic, so reduction gives
\[
r:\Aut(\Fp)\longrightarrow\Aut(\Phi).
\]
It is surjective: for $\beta\in\Aut(\Phi)$, apply Lemma~\ref{lem-lifting} to $q$ and $\beta q$. It is continuous, since each finite characteristic quotient of $\Phi$ pulls back to a characteristic quotient of $\Fp$.

Automorphism groups of finitely generated profinite groups are profinite \citep[Introduction, p.~727]{Romankov1993}. In the present case they are countably based: there are finitely many subgroups of each prescribed finite index, and intersections of all subgroups up to that index give a countable cofinal sequence of open characteristic subgroups. Thus $r(\E)$ is compact and closed. Each coordinate power family on $\Phi$ depends only on an exponent in $\Z_2^\times$, which is topologically generated by $-1$ and $5$. The images of the three two-coordinate power families, together with the finite signed $S_3$, therefore generate $r(\E)$ topologically with finitely many elements. This assertion concerns the image at the fixed prime $2$.

Roman'kov's Corollary~2 says that $\Aut(\Phi)$ is not topologically finitely generated \citep[p.~728]{Romankov1993}. If $r(\E)$ had finite index, its generators together with finitely many coset representatives would generate $\Aut(\Phi)$, a contradiction. Hence $\E$ has infinite index in $\Aut(\Fp)$. Lemma~\ref{lem-cantor} makes the index exactly continuum. Proposition~\ref{prop-discrete} gives $\Inn(\Fp)\subseteq\E$, so quotienting both groups by this subgroup induces a bijection of coset spaces. This proves the outer index assertion as well.

By Proposition~\ref{prop-discrete}, $\T\subseteq\E$. On abelianization, the determinant of every discrete automorphism is $1$ or $-1$, so continuity gives $\det(\T)\subseteq\{1,-1\}$. Conversely, the power maps $x\mapsto x^u$, $y\mapsto y$ give every determinant $u\in\widehat\Z^\times$ inside $\E$. There is consequently a surjection of coset sets
\[
\E/\T\longrightarrow\widehat\Z^\times/\{1,-1\}.
\]
The latter has continuum cardinality, already from its $2$-adic factor. The group $\E$ is compact metrizable and has at most continuum many elements, so $[\E:\T]=2^{\aleph_0}$. More concretely, a unit congruent to $2$ modulo $5$ gives a basis change of $C_5^2$ of determinant $2$, absent from the discrete image, whose determinants are $1,4$ modulo $5$.

Finally, the image of the discrete group on abelianization contains $\SL_2(\Z)$. Its closure contains $\SL_2(\widehat\Z)$: reduction of $\SL_2(\Z)$ is onto $\SL_2(\Z/n\Z)$ for each $n$. To see this, over each local factor $\Z/p^k\Z$, an invertible first column has a unit entry; elementary row operations reduce a determinant-one matrix to the identity. The Chinese remainder theorem applies these operations separately to all factors, and their coefficients lift to integers. Coordinate powers supply every $\operatorname{diag}(u,1)$. Together with $\SL_2(\widehat\Z)$ they give the whole $\GL_2(\widehat\Z)$.
\end{proof}

\begin{remark}\label{rem-metabelian}
For every prime $p$, the same argument gives continuum index for the elementary subgroup of the free pro-$p$ group of rank two and of the free metabelian pro-$p$ group of rank two, both in the full and outer automorphism groups. Indeed, the natural reduction of $\Aut(\Fp)$ is onto by Lemma~\ref{lem-lifting}. The unit group $\Z_p^\times$ is topologically finitely generated, and Roman'kov's theorem and Corollary~2 cover both target groups. Their inner groups are contained in the elementary images by density and Proposition~\ref{prop-discrete}; thus their full and outer coset spaces agree. Countable bases and Lemma~\ref{lem-cantor} finish the assertion.
\end{remark}

\section{A finite obstruction of order 256}\label{sec-witness}
We use $[A,B]=ABA^{-1}B^{-1}$ and conjugation $A\mapsto MAM^{-1}$.

\begin{lemma}\label{lem-H}
The set $H$ in \eqref{eq-H} is a group of order $256$ and exponent $8$. The subgroup
\[
D=\{1+fE_{24}+dE_{14}+gE_{25}+eE_{15}:f,d,g,e\in\F_2\}
\]
is elementary abelian and normal, and $H/D\cong C_4^2$. The commutator of a generating pair of $H$ has the form
\[
K(d,g,e)=1+E_{24}+dE_{14}+gE_{25}+eE_{15}.
\]
Its conjugacy class is determined exactly by
\begin{equation}\label{eq-iota}
\iota(K(d,g,e))=e+dg\in\F_2.
\end{equation}
Every fourth power in $H$ is central.
\end{lemma}
\begin{proof}
The first upper diagonal adds under multiplication of upper unitriangular matrices, so the two equalities defining $H$ are preserved. The identity belongs to $H$ and this finite multiplication-closed subset is a group. Its eight free binary entries give order $256$.

The four matrix units defining $D$ have pairwise zero products. Thus multiplication in $D$ adds their coefficients and every element has square one. If $M\in H$ has first upper diagonal $(a,a,b,b)$, direct multiplication gives
\begin{equation}\label{eq-Hconj}
\begin{split}
&M(1+fE_{24}+dE_{14}+gE_{25}+eE_{15})M^{-1}\\
&\quad=1+fE_{24}+(d+af)E_{14}+(g+bf)E_{25}
 +(e+ag+bd+abf)E_{15}.
\end{split}
\end{equation}
For example, the formula follows by equating $MN$ and $N'M$: their potentially different entries are $(1,4),(2,5),(1,5)$. This proves normality.

The coordinates of $H/D$ are $(a,c,b,h)$. The law on $(a,c)$ is
\[
(a,c)(a',c')=(a+a',c+c'+aa'),
\]
and the same law holds on $(b,h)$. Each factor has an element of order four and has order four, proving $H/D\cong C_4^2$. Every commutator is consequently in $D$. Its coefficient at $E_{24}$ is $a_A b_B+a_B b_A$, the determinant of the images of $A,B$ in the quotient with coordinates $(a,b)\in\F_2^2$. For a generating pair this determinant is one, proving the displayed commutator form.

When $f=1$, \eqref{eq-Hconj} acts on its three coordinates by
\[
(d,g,e)\mapsto(d+a,g+b,e+ag+bd+ab).
\]
This preserves $e+dg$. Conversely $a,b$ can take $(d,g)$ to any prescribed pair, and equality of $e+dg$ then forces exactly the required last coordinate. Thus the eight possible commutators form two conjugacy classes, distinguished by \eqref{eq-iota}.

Write $M=1+N$. In characteristic two, $M^4=1+N^4$, and the only possible nonzero entry of $N^4$ is $(1,5)$, with coefficient $a^2b^2=ab$. Hence
\[
M^4=1+abE_{15},\qquad M^8=1.
\]
The former matrix is central. Choosing $a=b=1$ gives an element of order eight.
\end{proof}

\begin{lemma}\label{lem-seeds}
Both pairs in \eqref{eq-seeds} generate $H$, and $\iota([X,Y_t])=t$.
\end{lemma}
\begin{proof}
Matrix multiplication gives
\[
K_t=[X,Y_t]=1+E_{24}+E_{25}+tE_{15}.
\]
Use the additive coordinates $(f,d,g,e)$ of $D$. Conjugating $K_t$ by $X$ and adding $K_t$ gives $E_{14}+E_{15}$. Conjugating by $Y_t$ and adding $K_t$ gives $E_{25}$. Conjugating $E_{14}+E_{15}$ by $Y_t$ gives $E_{14}$. These elements yield $E_{15}$, and then $K_t+E_{25}+tE_{15}$ yields $E_{24}$. The subgroup generated by $X,Y_t$ therefore contains $D$.

The images of $X,Y_t$ generate $H/D=C_4^2$: their first upper-diagonal parameters are the standard basis vectors, and their squares are $1+E_{13}$ and $1+E_{35}$. Thus they generate $H$. Their commutator has $(d,g,e)=(0,1,t)$, so \eqref{eq-iota} equals $t$.
\end{proof}

\begin{lemma}\label{lem-invariant}
For generating pairs of $H$, the quantity $\iota(A,B)=\iota([A,B])$ is invariant under every elementary operation and under simultaneous inner conjugation.
\end{lemma}
\begin{proof}
Put $c=[a,b]$ and $z=(ab)^{-1}$. The elementary word identities
\begin{align*}
[b,a]&=c^{-1},& [a^{-1},b]&=a^{-1}c^{-1}a,&
[a,b^{-1}]&=b^{-1}c^{-1}b,\\
[b,z]&=(ab)^{-1}c(ab),&[a,z]&=b^{-1}c^{-1}b
\end{align*}
show that the commutator of any two entries of a product-one triple, in either order, is conjugate to $c$ or $c^{-1}$. Inverting either chosen entry has the same property. This proves invariance of the commutator's conjugacy class up to inversion under signed permutations.

Every unit exponent on an element of $H$ has one of the four odd residues modulo eight. Since fourth powers are central, such a power is the original element or its inverse multiplied by a central element. Central factors have no effect on a commutator. Therefore an independent unit-power operation changes the commutator of its \emph{chosen} two entries only by conjugacy and inversion. Applying the displayed identities before and after the operation compares this with the commutator of the first two entries. This checks all three peripheral bases, not only $(x,y)$.

All generating-pair commutators lie in the elementary abelian group $D$, so inversion fixes them. Their conjugacy invariant is \eqref{eq-iota}, proving the first assertion. Simultaneous conjugation conjugates the commutator and preserves the same invariant.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm-index}, finite witness]
Lemma~\ref{lem-seeds} gives epimorphisms $\pi_t:\Fp\to H$ with the two distinct invariant values $t=0,1$. Lemma~\ref{lem-invariant} separates their elementary orbits. This separation survives passage to the closed group $\E$: its action on the finite set of epimorphisms is continuous. Indeed, the intersection of all open normal subgroups of index at most $|H|$ is characteristic and is contained in the kernel of every such epimorphism, so the action factors through a finite characteristic quotient.

Lemma~\ref{lem-lifting} supplies $\alpha\in\Aut(\Fp)$ with $\pi_0\alpha=\pi_1$. Thus the full group joins the two pairs. Finally, simultaneous conjugation preserves $\iota$, so the elementary separation persists on inner classes. This proves every finite assertion of the theorem.
\end{proof}

\begin{remark}\label{rem-ops-orbit-refinement}
The proof uses no enumeration of the generating pairs. As a supplementary finite check, the new program described in Section~\ref{sec-checks} finds $24576$ generating pairs and two elementary orbits of size $12288$, exactly the two invariant fibres. This last complete-orbit count is a computed refinement, not a premise of Theorem~\ref{thm-index}.
\end{remark}

\section{The tetrahedral operation group}\label{sec-tetrahedral}
Write $A_4$ as the affine group $\F_4\rtimes\langle\omega\rangle$, where $\omega^2+\omega+1=0$. Its law is
\begin{equation}\label{eq-affine}
(a,r)(b,s)=(a+\omega^r b,r+s),\qquad
a,b\in\F_4,\quad r,s\in\F_3.
\end{equation}
Its action on the four elements of $\F_4$ identifies it with the even permutations. We call $r$ the multiplier exponent.

\subsection{The three finite sets}
\begin{lemma}\label{lem-A4counts}
A pair $((a,r),(b,s))$ generates $A_4$ exactly when $(r,s)\ne(0,0)$ and the two elements do not commute. For each nonzero $(r,s)$ there are twelve generating lifts, forming one free inner-conjugation orbit. The eight inner classes are consequently the nonzero vectors of $\F_3^2$; the four $\Aut(A_4)$-classes are the projective lines.
\end{lemma}
\begin{proof}
A generating pair must map onto $C_3$ and cannot commute. Conversely, if its multiplier vector is nonzero and its commutator is nonidentity, that commutator is a nonzero translation. Conjugation by an element of nontrivial multiplier supplies its $\omega$-multiple. These two translations span $\F_4$ over $\F_2$, and the multiplier quotient is already generated, so the pair generates $A_4$.

For fixed $(r,s)\ne0$, the commuting condition is
\[
(1-\omega^s)a=(1-\omega^r)b.
\]
It is a nonzero linear equation over $\F_4$, with four solutions among the sixteen pairs $(a,b)$. Thus there are twelve generating lifts. Inner conjugation preserves the multiplier vector and acts freely on a generating pair, since $A_4$ has trivial centre. Its order is twelve, giving the asserted single orbit.

Conjugation by $S_4$ supplies twenty-four distinct automorphisms of $A_4$. Indeed, a permutation centralizing $A_4$ centralizes its regular translation subgroup; its centralizer on four points is that same translation subgroup. Commuting also with multiplication by $\omega$ forces the translation to be zero. There are at most twenty-four automorphisms: choose one generating pair with orders $(2,3)$, whose images have at most $3\cdot8$ possibilities. Hence $\Aut(A_4)=S_4$. The odd permutation $z\mapsto z^2$ negates the multiplier exponent, so it pairs the inner vectors $(r,s)$ and $(-r,-s)$. The resulting four classes are the projective lines.
\end{proof}

The ordered types in Theorem~\ref{thm-A4} follow according as $r+s=0$, $s=0$, $r=0$, or all three are nonzero. Each case comprises two nonzero multiplier vectors, hence twenty-four pairs. The discrete elementary operations induce all of $\GL_2(\F_3)$ on the multiplier vectors by Proposition~\ref{prop-discrete} and elementary row reduction. This action is faithful and has order $(9-1)(9-3)=48$. On projective lines its kernel is the two scalar matrices, giving the faithful group of order $24$, hence $S_4$. It remains to identify the image on the $96$ pairs.

\subsection{The common tetrahedral quotient}
Let $\mathcal K$ be the set of kernels of epimorphisms $F_2\to A_4$. Two epimorphisms have the same kernel exactly when they differ by an automorphism of their target. Thus $|\mathcal K|=4$. Define
\begin{equation}\label{eq-universal}
K=\bigcap_{N\in\mathcal K}N,\qquad G=F_2/K.
\end{equation}
The subgroup $K$ is characteristic. Evaluation at one epimorphism for each kernel embeds $G$ into $A_4^4$. The operation image on all epimorphisms is faithfully the image
\[
L=\operatorname{im}\bigl(\Aut(F_2)\longrightarrow\Aut(G)\bigr):
\]
an automorphism fixes every epimorphism exactly when it fixes their common quotient.

\begin{lemma}\label{lem-universal}
The group $G$ has the form $V\rtimes T$, where $T=\F_3^2$, $V=G'\cong I$ as an $\F_2[T]$-module, and $|G|=2^8\cdot9=2304$. It has trivial centre.
\end{lemma}
\begin{proof}
In the multiplier quotient $C_3^4$ of $A_4^4$, the image of $G$ is $T=\F_3^2$. The four coordinates are its four nonzero characters to $C_3$ up to inversion, indexed by the four projective lines in the dual space. They span the dual, so this image has dimension two.

The commutator subgroup $G'$ lies in the translation group $(\F_4)^4$, is invariant under the induced $T$-action, and projects onto each coordinate, since each projection of $G$ is all of $A_4$ and $A_4'=\F_4$. The four coordinate modules are distinct irreducible two-dimensional $\F_2[T]$-modules. This assertion can be used without a semisimplicity theorem: for a coordinate character $\chi$, the operator
\[
e_\chi=\sum_{t\in\ker\chi}t\in\F_2[T]
\]
is identity on that coordinate, since the kernel has three elements. On any different coordinate, $\ker\chi$ acts through all of $C_3$, so the operator is $1+\omega+\omega^2=0$. These operators are the four coordinate projectors. Applying them to $G'$ and using its surjective projections proves
\[
G'=(\F_4)^4=V.
\]
In particular, $G/V=T$ and $|G|=2^8\cdot9$.

A Sylow $3$-subgroup of $G$ has order nine and intersects $V$ trivially; it is a complement, identified with $T$. The character decomposition
\[
\F_2[T]\cong\F_2\oplus\F_4^4
\]
identifies its augmentation module with $V$. One may verify the decomposition by the trivial character and the four nontrivial character pairs: their evaluation maps give the five field factors, of total $\F_2$-dimension $1+4\cdot2=9$.

The module $V$ has no nonzero $T$-fixed vector, and the four characters make the $T$-action faithful. A central element of $G$ must therefore have trivial image in $T$, and then lie in $V^T=0$. Thus $Z(G)=1$.
\end{proof}

\subsection{The congruence kernel acts by inner automorphisms}
\begin{lemma}\label{lem-level3}
The kernel of $\GL_2(\Z)\to\GL_2(\F_3)$ is the normal closure of the cube of an elementary transvection.
\end{lemma}
\begin{proof}
Put
\[
S=\begin{pmatrix}0&-1\\1&0\end{pmatrix},\qquad
U=\begin{pmatrix}1&1\\0&1\end{pmatrix}.
\]
Euclidean elimination shows that $S,U$ generate $\SL_2(\Z)$. They satisfy $S^4=1$ and $(SU)^3=S^2$. In the quotient by the normal closure of $U^3$, the element $z=S^2=(SU)^3$ is central: it commutes with $S$ and $SU$, hence with $U$. Its order divides two. Modulo $z$, the quotient is generated by $a,b$ satisfying
\[
a^2=b^3=(ab)^3=1.
\]
These relations define a group of order at most twelve. Indeed, put $a_0=a$, $a_1=bab^{-1}$ and $a_2=b^2ab^{-2}$. The relation $(ab)^3=1$ gives $a_0a_1a_2=1$. Since all three are involutions, $a_2=a_1a_0$ is an involution, so $a_0,a_1$ commute. They generate a normal group of order at most four, with quotient generated by $b$ of order at most three. The original quotient of $\SL_2(\Z)$ therefore has order at most twenty-four.

Reduction modulo three maps it onto $\SL_2(\F_3)$, of order twenty-four, because $U^3$ reduces to identity and elementary matrices generate the latter group. This proves equality and identifies the kernel for $\SL_2$. Conjugation by $\operatorname{diag}(-1,1)$ sends $U$ to $U^{-1}$, so that normal closure is also normal in $\GL_2(\Z)$. Finally, an integral matrix reducing to identity modulo three has determinant $+1$, since its determinant is $\pm1$. This proves the assertion for $\GL_2$.
\end{proof}

\begin{lemma}\label{lem-innerkernel}
For the group $L\leq\Aut(G)$, reduction to $G/V=T$ gives an exact sequence
\[
1\longrightarrow\Inn(G)\longrightarrow L
\longrightarrow\GL_2(\F_3)\longrightarrow1.
\]
Consequently $|L|=2304\cdot48=110592$.
\end{lemma}
\begin{proof}
The inner automorphisms of $F_2$ induce all of $\Inn(G)$, which is isomorphic to $G$ because its centre is trivial. Reduction maps $L$ onto $\GL_2(\F_3)$, as already proved on the multiplier vectors.

Consider the Nielsen transformation $Q:x\mapsto xy$, $y\mapsto y$. Its cube sends $x$ to $xy^3$. We claim that on $G$ this cube is conjugation by the fixed word
\begin{equation}\label{eq-innerword}
w=x^{-1}y^3x.
\end{equation}
It is enough to check every epimorphism to $A_4$. For a generating pair $(A,B)$, if $B$ has order three then both transformations are identity. Otherwise $B=(b,0)$ is a nonzero translation and $A=(a,r)$ has $r\ne0$. The word $A^{-1}B^3A$ is the translation $v=\omega^{-r}b$. Its conjugation fixes $B$ and changes the translation part of $A$ by
\[
(1+\omega^r)v=(1+\omega^r)\omega^{-r}b=\omega^r b,
\]
using $r=1$ or $2$ and $1+\omega+\omega^2=0$. This is exactly multiplication of $A$ by $B$. Thus \eqref{eq-innerword} proves the claim.

Nielsen's identification $\Out(F_2)=\GL_2(\Z)$ says that the kernel of abelianization is the inner group \citep[Section~7, p.~9]{Jones2013}. By Lemma~\ref{lem-level3}, any automorphism of $F_2$ acting trivially on $T$ is, modulo inner automorphisms, a product of conjugates of $Q^3$ and its inverse. Each such conjugate induces an inner automorphism of $G$, by \eqref{eq-innerword}. Hence the kernel in $L$ is precisely $\Inn(G)$, proving the sequence and the order.
\end{proof}

\subsection{Splitting the elementary tetrahedral image}
\begin{lemma}\label{lem-splitting}
The group $L$ is isomorphic to $I\rtimes\AGL_2(\F_3)$ with the module action specified in Theorem~\ref{thm-A4}.
\end{lemma}
\begin{proof}
Fix a complement $T$ in $G=V\rtimes T$ as in Lemma~\ref{lem-universal}. Every complement to $V$ is a Sylow $3$-subgroup. Sylow conjugacy shows that these complements are conjugate by elements of $V$: any conjugator in $G=VT$ can have its $T$-factor removed. This conjugation is unique. Indeed, if $v\in V$ normalizes $T$, each commutator $[v,t]$ lies in $V\cap T=1$, so $v\in V^T=0$.

The subgroup $V=G'$ is characteristic. Every automorphism of $G$ takes $T$ to another complement, and a unique inner automorphism from $V$ restores $T$. Consequently
\begin{equation}\label{eq-autG}
\Aut(G)=V\rtimes N_{\Aut(G)}(T).
\end{equation}
An automorphism in this normalizer is given by an automorphism of $T$ and an intertwining linear map on $V$. Under $V\cong I$, every element of $\GL_2(\F_3)$ has such a map: permute the group-algebra basis by its linear action on $T$. The kernel consists of the $T$-linear automorphisms of $V$. The four distinct irreducible character modules have endomorphism fields $\F_4$, so this kernel is
\[
W=\Aut_T(V)\cong(\F_4^\times)^4\cong(\F_3)^4.
\]
Thus \eqref{eq-autG} becomes
\begin{equation}\label{eq-autG2}
\Aut(G)=V\rtimes\bigl(W\rtimes\GL_2(\F_3)\bigr).
\end{equation}
The inner copy of $T$ embeds in $W$ through its four characters. It is a two-dimensional $\F_3$-subspace stable under $\GL_2(\F_3)$.

By Lemma~\ref{lem-innerkernel}, $L$ contains $V\rtimes T$ and its kernel on $T$ is exactly this inner subgroup. Its image $L/V$ in $W\rtimes\GL_2(\F_3)$ therefore has kernel $T$ and surjects onto $\GL_2(\F_3)$. Passing to $(W/T)\rtimes\GL_2(\F_3)$, it is the graph of a cocycle
\[
f:\GL_2(\F_3)\longrightarrow W/T,
\qquad f(gh)=f(g)+g f(h).
\]
The central element $z=-I$ acts on $W$ by inversion. To verify this, it replaces each character $\chi$ by $\chi^{-1}$ on its $\F_4$ factor, so its intertwiner is Frobenius and conjugates scalar multiplication by $\lambda$ to multiplication by $\lambda^2=\lambda^{-1}$. In additive $\F_3$ notation the action is $-1$, also on $W/T$.

Compare $f(gz)$ and $f(zg)$. Centrality gives
\[
f(g)+g f(z)=f(z)-f(g),\qquad
f(g)=c-gc,\quad c=\tfrac12 f(z).
\]
Division by two is valid over $\F_3$. Thus the cocycle is a coboundary. Conjugate $L/V$ by any lift of $-c$ in $W$. Its image in $(W/T)\rtimes\GL_2(\F_3)$ is now the zero graph, so the conjugated subgroup lies in $T\rtimes\GL_2(\F_3)$. The two groups have the same order and therefore coincide. Lifting back through $V$ gives
\[
L\cong V\rtimes\bigl(T\rtimes\GL_2(\F_3)\bigr).
\]
On $V=I$, translations in $T$ act by left multiplication on the group-algebra basis and the linear group acts by its linear permutation of that basis. This is exactly the augmentation module for the nine-point affine action, proving the claim.
\end{proof}

\begin{corollary}\label{cor-fulltetra}
The full profinite automorphism image on the $96$ tetrahedral pairs is $\Aut(G)$, of order $2^8\cdot3^4\cdot48=995328$. Its elementary subgroup has index nine.
\end{corollary}
\begin{proof}
The intersection of the kernels of all epimorphisms $\Fp\to A_4$ is characteristic, and its quotient is the same finite group $G$ as in \eqref{eq-universal}. Every automorphism of $G$ lifts to $\Aut(\Fp)$ by Lemma~\ref{lem-lifting}, applied to the quotient map and its composite with that automorphism. The action of $\Aut(G)$ on the epimorphisms $G\to A_4$ is faithful because their kernels have trivial intersection. Formula~\eqref{eq-autG2} gives its order, and Lemma~\ref{lem-innerkernel} gives the ratio nine.
\end{proof}

\begin{proof}[Completion of Theorem~\ref{thm-A4}]
Lemma~\ref{lem-A4counts} gives the three set sizes and the two quotient actions. Lemmas~\ref{lem-innerkernel} and~\ref{lem-splitting} give the faithful action on all pairs and its structure, and Corollary~\ref{cor-fulltetra} gives its index in the full finite image. Proposition~\ref{prop-discrete} supplies the displayed three generators. Finally, $A_4$ has exponent six and every unit modulo six is $1$ or $-1$, so all profinite elementary operations on this finite set already occur discretely. Taking closure changes no finite image.
\end{proof}

\section{Universal relations and finite exponents}\label{sec-relations}
\subsection{The universal power presentation has a kernel}
Let $\Gamma=\{1,-1\}$ or let $\Gamma=\widehat\Z^\times$ be regarded as an abstract group. Consider
\[
U_\Gamma=\left(\mathop{*}_{|J|=2}\Gamma^J\right)\rtimes S_3,
\]
where $S_3$ permutes the three labelled factors and their coordinates. This is the universal group imposing multiplication within each power family, commutation of its two coordinates, and covariance under the signed permutations. Its natural image is the abstract group generated by the elementary operations. In the profinite category, put
\[
\mathcal P=\coprod_{|J|=2}^{\mathrm{profinite}}(\widehat\Z^\times)^J.
\]
The analogous continuous maps have targets $\N$ and $\E$.

\begin{proposition}\label{prop-relation}
The natural map from $U_\Gamma$ to the corresponding abstract elementary group is surjective and noninjective in both cases. The continuous maps
\[
\mathcal P\twoheadrightarrow\N,\qquad
\mathcal P\rtimes S_3\twoheadrightarrow\E
\]
are also noninjective.
\end{proposition}
\begin{proof}
The defining operations satisfy the stated multiplication, commutation and covariance relations, so the universal properties give the maps. The abstract images are the generated groups. The continuous images are compact and contain every respective generator, so they are exactly the stated closed groups.

Let $a$ be inversion of $h_2$ with $h_1$ fixed, in the factor $\{1,2\}$, and let $b$ invert both entries in the factor $\{0,1\}$. Their images on the fixed basis are
\[
a:(x,y)\mapsto(y^{-1}x^{-1}y^{-1},y),\qquad
b:(x,y)\mapsto(x^{-1},y^{-1}).
\]
Both $ab$ and $ba$ send $(x,y)$ to $(yxy,y^{-1})$. Thus $abab$ maps to identity. In the abstract free product it is a nonempty reduced word of length four in two different factors, so it is nonidentity.

To detect the same word in $\mathcal P$, use reduction $\widehat\Z^\times\to(\Z/3\Z)^\times=C_2$ on the $h_2$ coordinate of the $\{1,2\}$ factor and on the $h_0$ coordinate of the $\{0,1\}$ factor. Map these two copies of $C_2$ to two reflections generating the dihedral group of order eight, and map all other coordinates trivially. The free profinite product maps continuously to this finite group; the images of $a,b$ have product of order four, so $abab$ has nonidentity image. It is consequently nonidentity in $\mathcal P$, and also in its semidirect product with $S_3$, where $\mathcal P$ embeds as a factor.
\end{proof}

\begin{remark}\label{rem-ops-profinite-universal}
The distinction between an abstract and a profinite universal group matters. Reduction of profinite units modulo three gives a retraction between the corresponding abstract free products. In the profinite category its target is instead the free \emph{profinite} product of the three finite groups $C_2^2$. A continuous map from a compact group cannot retract onto their infinite discrete free product. Proposition~\ref{prop-relation} makes no claim to determine the entire kernel.
\end{remark}

\subsection{The six involutions}
\begin{proposition}\label{prop-six}
The six coordinate inversions have the following formulas:
\[
\begin{array}{ccl}
\text{retained basis}&\text{inverted entry}&\text{images of }(x,y)\\\hline
\{h_0,h_1\}&h_0&(x^{-1},y)\\
\{h_0,h_1\}&h_1&(x,y^{-1})\\
\{h_1,h_2\}&h_1&(xy^2,y^{-1})\\
\{h_1,h_2\}&h_2&(y^{-1}x^{-1}y^{-1},y)\\
\{h_0,h_2\}&h_0&(x^{-1},x^2y)\\
\{h_0,h_2\}&h_2&(x,x^{-1}y^{-1}x^{-1}).
\end{array}
\]
Among the six $S_3$-conjugates of $R$, precisely $R$ itself and $s_{(01)}Rs_{(01)}^{-1}$ commute with $R$. In particular the displayed assertion with transposition $(02)$ in scan~094 is false.
\end{proposition}
\begin{proof}
Each row follows by inverting the specified entry, fixing the other retained entry, and solving $h_0h_1h_2=1$ for the omitted entry. This proves the formulas and their involutive character. The signed permutations act transitively and freely on these six labelled inversions, so this is also the list of conjugates of $R$.

The first two rows invert separate members of the same basis and commute. The other four have, on integral abelianization, an off-diagonal entry $2$ or $-2$; they do not commute with the diagonal matrix of $R$. Their failure already persists modulo three. Explicitly, for $Q=s_{(02)}Rs_{(02)}^{-1}$, the fourth row gives
\[
RQ(x)=y^{-1}xy^{-1},\qquad QR(x)=yxy,
\]
whose exponent vectors differ modulo three. Hence they are unequal in both the discrete and profinite groups.
\end{proof}

On scan~084 the second forced-product formula appears to repeat the index~$2$; whatever the reading, with $h_1\mapsto h_1^u$ and $h_2\mapsto h_2^v$, the product-one relation forces
\[
h_0\mapsto h_2^{-v}h_1^{-u}.
\]
This is a mathematical correction determined by the relation, independent of the unresolved reading of the second subscript. The commuting relation with $(01)$, used for the same-basis universal presentation, is valid.

\subsection{Exponent quotients and extra profinite powers}
\begin{proposition}\label{prop-exponent}
Let $n$ be a positive integer. For a finite group of exponent dividing $n$, the elementary action depends on each profinite unit only through $(\Z/n\Z)^\times$. The elementary profinite and discrete images coincide for every such finite group if and only if $n\in\{1,2,3,4,6\}$. The characteristic quotient of $\Fp$ obtained by imposing $g^n=1$ for every $g\in F_2$ has exponent dividing $n$ and supports this action on all such finite targets.
\end{proposition}
\begin{proof}
An element of exponent dividing $n$ has $A^u$ determined by $u\bmod n$. The reduction map from profinite units onto $(\Z/n\Z)^\times$ is surjective, so the power factors can be replaced by this finite unit group. The units are all represented by $1,-1$ exactly when $n\in\{1,2,3,4,6\}$. Indeed, an odd prime divisor must be $3$ to keep Euler's totient at most two, its exponent is at most one, the power of two is at most four, and the factor $12$ has four units. This proves equality in the five stated cases.

For every other $n$, choose a unit $u\not\equiv\pm1\pmod n$. On the standard generating pair of $C_n^2$, the profinite power operation with exponents $(u,1)$ induces $\operatorname{diag}(u,1)$. Every discrete free-group automorphism induces an integral matrix of determinant $1$ or $-1$, so its reduction cannot equal this matrix. The two finite images are therefore different, proving necessity. For the last assertion, the continuous map $g\mapsto g^n$ extends the imposed relation from the dense subgroup $F_2$ to $\Fp$. The closed normal subgroup it generates is then invariant under every automorphism, and every finite target of exponent dividing $n$ factors through its quotient.
\end{proof}

\section{Further questions and finite computations}\label{sec-checks}
What is the full kernel of the universal map in Proposition~\ref{prop-relation}, and what presentation does it give for $\E$? Which invariants classify elementary orbits on the generating pairs of a general finite group? The relation exhibited here and the binary invariant for $H$ answer particular cases of these questions.

The accompanying \href{https://raw.githubusercontent.com/KokunoYumeto/combinatorial-geometry-and-topology-workbench/main/work/WB-0048/v3/checks/run_code/operations_check.py}{Python program} uses only the standard library. It constructs $A_4$ as the even permutations of four letters, tests generation by finite closure, and enumerates the three operation images, obtaining orders $110592$, $48$ and $24$. It also constructs the common quotient in $A_4^4$, obtaining order $2304$ and a translation subgroup of order $256$, and verifies \eqref{eq-innerword} on all $96$ generating pairs.

For $H$, the program constructs the matrices from their entries, computes their multiplication table, and verifies exponent eight, central fourth powers, and generation by both witness pairs. It exhausts the elementary action on the $24576$ pairs with independent images in $\F_2^2$, obtaining two orbits of size $12288$. Each orbit contains a verified generating witness, so every pair in those orbits generates. The proofs in Sections~\ref{sec-witness} and~\ref{sec-tetrahedral} establish the main results without relying on these enumerations.

\section*{Authorship and license}
GPT-6 Astra (OpenAI), ChatGPT Pro mode, proved the results and wrote the paper, except the opening paragraph of Section~1, which Claude Fable 5.2 (Anthropic) at effort max wrote, and the title, which Claude Opus~5.5 (Anthropic) at effort max wrote. Gemini~4 Neon (Google) at extra high effort proofread the paper and edited two sentences. No human has checked this paper. This paper is released under \href{https://creativecommons.org/publicdomain/zero/1.0/}{CC0~1.0 Universal}.

\begingroup\small
\raggedright

\endgroup

\end{document}